\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={The exact price of anarchy under presumed costs in multidimensional congestion games with affine costs, proving a conjecture of Bilò, Flammini, Gallotti and Vinci},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\newcommand{\Pres}{\mathrm{Pres}}
\newcommand{\Perc}{\mathrm{Perc}}

\title{The exact price of anarchy under presumed costs in multidimensional congestion games with affine costs, proving a conjecture of Bilò, Flammini, Gallotti and Vinci}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
In a $d$-dimensional congestion game the players form $d+1$ groups, of which one sees everybody and each
of the others sees only itself and the first. For affine costs and pure Nash equilibria we determine
the price of anarchy with respect to the weighted sum of the costs that the players presume, for every $d\ge2$,
both for unweighted and for weighted players. Both values lie between $d+1$ and $d+2$, which proves a
conjecture of Bil\`o, Flammini, Gallotti and Vinci, who had found the unweighted value for $d=2$ and the
upper bound for weighted players. With respect to the weighted sum of the costs that the players actually pay, we
show that the price of anarchy is asymptotic to $(2^{2/3}/3)d^{4/3}$ in both cases, where the known upper bound
was quadratic. The upper bounds come from weighted sums of the equilibrium conditions. For unweighted
players and presumed costs, the price of anarchy is attained by a game. All numbered
statements are checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under
the author's direction.
\end{abstract}
\medskip


\section{Introduction}

How much worse can traffic become when drivers know only about part of the traffic? Bil\`o, Flammini,
Gallotti and Vinci \cite{BFGV} model this by \emph{multidimensional congestion games}. For
affine costs and pure Nash equilibria, we find how the loss grows with the number $d$ of groups that do
not see each other: it is linear in $d$ under the weighted sum of presumed costs, and of order $d^{4/3}$
under the weighted sum of the costs actually paid.

In an affine weighted congestion game there are finitely many resources, and each of $n\ge2$ players $i$ has a
weight $w_i>0$ and a nonempty family of sets of resources, the \emph{strategies} of $i$. A \emph{profile}
$\sigma=(\sigma_1,\dots,\sigma_n)$ consists of one strategy $\sigma_i$ for each player $i$. The \emph{load}
$n_r(\sigma)$ of a resource $r$ is the total weight of the players $i$ with $r\in\sigma_i$, and the cost of $r$ is
$\alpha_rn_r(\sigma)+\beta_r$ with $\alpha_r,\beta_r\ge0$. The game is \emph{unweighted} if all $w_i=1$. For $d\ge2$, a
\emph{$d$-dimensional} game has its players partitioned into (possibly empty) clusters $C_0,\dots,C_d$. A player in
$C_0$ sees all players, and a player in $C_j$, $j\ge1$, sees those in $C_0\cup C_j$. The
\emph{presumed cost} $\hat c_i(\sigma)$ of player $i$ is the sum of the costs of the resources in $\sigma_i$
at the loads caused by the players that $i$ sees. The
\emph{perceived cost} $c_i(\sigma)$, which $i$ actually pays, is the same sum at the true loads. A profile is a
\emph{pure Nash equilibrium} if no player can lower their presumed cost by changing strategy alone. The two
social costs are
\[
\Pres(\sigma)=\sum_i w_i\hat c_i(\sigma),\qquad \Perc(\sigma)=\sum_i w_ic_i(\sigma).
\]
For each of them, the \emph{price of anarchy} of a class of games is the supremum of the ratio of the social
cost of a pure Nash equilibrium to the minimum social cost over all profiles, taken over all games of the class in which
this minimum is positive and all their pure Nash equilibria.

Bil\`o et al.\ proved the following \cite[Theorems~1, 3 and~4, Corollary~1]{BFGV}. For $\Pres$ and weighted players,
the price of anarchy is at most the number $W_d$ below, and $W_d\le d+2$. For $\Perc$ it is at most $d\,W_d$, by a
theorem of Fotakis, Gkatzelis, Kaporis and Spirakis \cite{FGKS} on games in which an arbitrary undirected graph
describes which pairs of players see each other. For $d=2$ and unweighted players the prices of anarchy are $119/33$
and $35/8$ for $\Pres$ and $\Perc$, respectively. For $\Pres$, Bil\`o et al.\ conjectured ``that the upper bound of $O(d)$ for the
price of anarchy of $d$-dimensional weighted congestion games is asymptotically tight (with respect to
$d$), even for unweighted games'' \cite[Section~7]{BFGV}.

\begin{theorem}\label{thm:main}
Let $d\ge2$, and consider $d$-dimensional affine congestion games.
\begin{enumerate}
\item[(a)] For $\Pres$ and unweighted players, the price of anarchy is attained by a game and equals
\[
U_2=119/33,\qquad U_3=93/20,\qquad
U_d=(2d+1)(d^2+5d+5)/((2d+5)(d+1))\quad(d\ge4).
\]
\item[(b)] For $\Pres$ and weighted players, the price of anarchy is
$W_d=(d+2+\sqrt{d^2+4d})/2$.
\item[(c)] For $\Perc$, the price of anarchy is at least $(4/3)(d/2)^{4/3}$ and at most
$(4/3)(d/2)^{4/3}+3d$, both for unweighted and for weighted players.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:linear}
For every $d\ge2$ we have $d+1<U_d<W_d<d+2$.
\end{corollary}

\begin{corollary}\label{cor:limit}
For $\Perc$, the price of anarchy divided by $d^{4/3}$ tends to $2^{2/3}/3$ as $d\to\infty$, both for
unweighted and for weighted players.
\end{corollary}

Corollary~\ref{cor:linear} proves the conjecture of Bil\`o et al., since $U_d>d+1$ holds already for
unweighted players. New in Theorem~\ref{thm:main} are part (a) for $d\ge3$, the lower bound in (b), and
part (c), which lowers the exponent from $2$ to $4/3$. For $d=2$ and unweighted players the upper bound in
(c) is $22/3$, which is weaker than the known value $35/8$, and we do not find the exact price of anarchy for $\Perc$ in the other cases. The upper bounds do not need a positive minimum:

\begin{observation}\label{obs:zero}
Let $\sigma$ be a pure Nash equilibrium and $\tau$ any profile of a $d$-dimensional affine congestion
game, $d\ge2$. Then $\Pres(\sigma)\le W_d\Pres(\tau)$ and
$\Perc(\sigma)\le((4/3)(d/2)^{4/3}+3d)\Perc(\tau)$, and $\Pres(\sigma)\le U_d\Pres(\tau)$ if the game is
unweighted.
\end{observation}

\section{Idea of the proof}\label{sec:proof}

The complete proof is in Lean (Section~\ref{sec:lean}). We describe its ideas.

\paragraph{Upper bounds.} Let $\sigma$ be an equilibrium and $\tau$ another profile. If player $i$ moves
to $\tau_i$, the load that $i$ sees on a resource of $\tau_i$ grows by at most $w_i$. So the presumed cost
of $i$ in $\sigma$, minus this bound for the cost after the move, is at most $0$. We multiply this difference by $w_iu$ if $i\in C_0$ and by $w_iv$ otherwise, where $u,v\ge0$, and add
over all $i$. For the upper bound $U$, it then suffices that each resource contributes to
the social cost of $\sigma$ at most $U$ times what it contributes to that of $\tau$, plus its part of this
nonpositive sum. For unweighted players, this is the dual program of \cite[Section~6.1]{BFGV}. The
condition is linear in $\alpha_r$ and $\beta_r$. Constant costs are easily dealt with, so let the cost of
the resource be its load.

Consider (a). Let $a$ and $b_k$, $k=1,\dots,d$, be the numbers of players of $C_0$ and $C_k$ on the resource in $\sigma$, and
$c$ and $e_k$ those in $\tau$. We divide the terms that involve $C_0$ alone equally among the $d$ other clusters. Summing over
$k=1,\dots,d$, the bound with the factor $U$ then follows if, for all integers $a,b,c,e\ge0$,
\begin{multline*}
a^2/d+2ab+b^2\le U(c^2/d+2ce+e^2)
+u((a-c)(a/d+b)-c/d)+v((b-e)(a+b)-e).
\end{multline*}
For fixed $a+b$ and $c+e$, the right side minus the left side is concave in $a$ and in $c$. So we may
assume that one of $a,b$ and one of $c,e$ is zero, and the remaining inequalities in two integers hold
with $U=U_d$ and
\[
u=1+d(2d+1)/((2d+5)(d+1)),\qquad v=(2d+1)(2d+3)/((2d+5)(d+1))\qquad(d\ge4),
\]
while $(u,v)$ is $(51/33,50/33)$ for $d=2$, as in \cite{BFGV}, and $(93/60,91/60)$ for $d=3$.
Here it matters that the loads are integers, since the inequality can fail for real $b$.

For (b) and (c), let $a,b_k,c,e_k$ be total weights (loads) instead of numbers of players. Since
$\sum w_i^2\le(\sum w_i)^2$, we may replace the terms $-c/d$ and $-e$ by $-c^2/d$ and $-e^2$. For (b) we
take $u=v=2W_d/(W_d+1)$, which recovers the upper bound of Bil\`o et al. For (c), the resource
contributes $(a+\sum_kb_k)^2$ to $\Perc(\sigma)$. We put $t=(d/2)^{1/3}$ and take
$u=1+(4/3)t^2$ and $v=(4/3)d$. Moving load between $C_0$ and the other clusters again reduces the bound to the
cases where the players of $\sigma$ on the resource are all in $C_0$ or all outside it.

\paragraph{Games for (a).} The cases of equality for $d\ge4$ include $(a,b,c,e)=(0,1,1,0)$, $(d+1,0,0,1)$ and $(d+2,0,0,1)$. They
suggest resources of two kinds. One of the first kind is used by $k$ players from each of $C_1,\dots,C_d$ in
$\sigma$ and by one player of $C_0$ in $\tau$. One of the second kind is used by $l$ players of $C_0$ in
$\sigma$ and by one player from each of $C_1,\dots,C_d$ in $\tau$. The costs are multiples of the load, with the following
coefficients.
\begin{center}
\begin{tabular}{c|l|l}
$d$ & first kind & second kind\\\hline
$2$ & $16$ for $k=1$, \ $3$ for $k=2$ & $7$ for $l=3$\\
$3$ & $29$ for $k=1$, \ $4$ for $k=2$ & $9$ for $l=4$\\
$\ge4$ & $d^2+5d+5$ for $k=1$ & $1$ for $l=d+1$, \ $d+1$ for $l=d+2$
\end{tabular}
\end{center}
To obtain a game, we take one resource for each coefficient in row $d$ of the table, and $M$ players in each
cluster, where $M\ge l$ for all $l$ in that row ($M\ge d+2$ for $d\ge4$). We number the players of each cluster cyclically, let each resource be used in $\sigma$ and in $\tau$ by
blocks of consecutive players of the clusters concerned, and replace it by its $M$ cyclic shifts. Each player may choose between all their resources in $\sigma$ and all those in $\tau$.
By symmetry the players of a cluster have equal costs. The coefficients are chosen so that every
player is indifferent between the two strategies when the others play $\sigma$, and $\Pres(\sigma)/\Pres(\tau)=U_d$.
For $d\ge4$ the indifference amounts to
\[
d^2+5d+5=(d+2)+(d+1)(d+3)\quad\text{and}\quad (d+1)(d^2+5d+5)=(d+1)^2+(d+1)(d+2)^2.
\]

\paragraph{Games for (b).} We adapt the path of resources that Bhawalkar, Gairing and Roughgarden
\cite[Section~4.1]{BGR} use for weighted players who all see each other. Let $\rho=\sqrt{W_d}$, so that $\rho^2=1+\sqrt d\,\rho$. Stage $s=0,1,\dots,2N-1$ consists of
one player of $C_0$, of weight $\rho^{-s}$, if $s$ is even, and of one player from each of
$C_1,\dots,C_d$, of weight $\rho^{-s}/\sqrt d$, if $s$ is odd. Each stage $s$ has a single resource, shared by all its players, whose cost
is $\rho^{2s}$ times the load. A player of stage $s$ chooses between the resource of stage $s$ and that of stage $s-1$. For $s=0$ the alternative is
a further resource whose cost is the load. If all choose the resource of their own stage, a player of stage $s\ge1$ sees all
players of stage $s-1$ and would, on moving there, have the same presumed cost as before, by the equation for $\rho$. So this is an
equilibrium, and each stage contributes $1$ to $\Pres$. If all move, no player sees another on the same
resource, and $\Pres$ is $1+(2N-1)/W_d$. The ratio tends to $W_d$ as $N\to\infty$.

\paragraph{Games for (c).} Let $t=(d/2)^{1/3}$ and $m=\lfloor t\rfloor$. One resource, whose cost is the load, is used by one player from each of
$C_1,\dots,C_d$ in $\sigma$ and by $m$ players of $C_0$ in $\tau$. For each $j=1,\dots,d$, a resource whose cost
is the load divided by $m+1$ is used by $m$ players of $C_0$ in $\sigma$ and by one player of $C_j$ in $\tau$. With $M\ge m$ players in each cluster, the $M$ cyclic shifts as above make this an unweighted game, with $\sigma$ an equilibrium. The players outside $C_0$ presume that they are alone
on the first resource, where the load is $d$. Per shift, $\Perc(\sigma)$ is therefore at least $d^2=4t^6$, while
$\Perc(\tau)=m^2+d/(m+1)\le t^2+2t^3/t=3t^2$. This gives a ratio of at least $(4/3)t^4=(4/3)(d/2)^{4/3}$.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main}, Corollaries~\ref{cor:linear} and~\ref{cor:limit} and Observation~\ref{obs:zero}
are proved in Lean~4 with Mathlib, from the definitions above, with no other theorem assumed and only
Lean's standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In the file \texttt{Challenge.lean} of the
\href{https://github.com/6/clank-lab/tree/multidimensional-congestion-v1/results/multidimensional-congestion}{code},
\texttt{Game d} is the type of $d$-dimensional weighted affine congestion games, with the clusters given by
a map to $\{0,\dots,d\}$. As in \cite{BFGV}, a strategy may be any set of resources, including the empty set. Allowing empty clusters does not
change the prices of anarchy, since a player whose only strategy is the empty set can be added to any cluster. For a class \texttt{P} of games and a social cost
\texttt{C}, the set \texttt{ratios P C} consists of the numbers $C(\sigma)/C(\tau)$, where $\sigma$ is a
pure Nash equilibrium and $\tau$ a profile of minimum and positive social cost of a game in \texttt{P}.
Its least upper bound is the price of anarchy. With \texttt{unweightedPrice d}${}=U_d$,
\texttt{weightedPrice d}${}=W_d$ and \texttt{lower d}${}=(4/3)(d/2)^{4/3}$, Theorem~\ref{thm:main} is
\begin{quote}\ttfamily\small\frenchspacing
theorem pres\_unweighted (hd : 2 $\le$ d) :\\
\hspace*{2em}IsGreatest (ratios Game.Unweighted Game.pres) (unweightedPrice d)\\[3pt]
theorem pres\_weighted (hd : 2 $\le$ d) :\\
\hspace*{2em}IsLUB (ratios weighted Game.pres) (weightedPrice d)\\[3pt]
theorem perc\_bounds (hd : 2 $\le$ d) (hP : P = Game.Unweighted $\vee$ P = weighted) :\\
\hspace*{2em}$\exists$ p, IsLUB (ratios P Game.perc) p $\wedge$ lower d $\le$ p $\wedge$ p $\le$ lower d + 3 * d
\end{quote}
where \texttt{weighted} is the class of all games and we omit the types of \texttt{d} and \texttt{P}. Corollaries~\ref{cor:linear} and~\ref{cor:limit} are
\texttt{linear\_growth} and \texttt{perc\_limit}, and Observation~\ref{obs:zero} is
\texttt{upper\_bounds}. The remarks in Section~\ref{sec:proof} on how the
games were found, on the cases of equality in the bound and on real $b$ are not formalized. Models from OpenAI
produced the mathematics and its formalization, and a model from Anthropic the file \texttt{Challenge.lean} and the text.

\end{document}